\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=.95in]{geometry}
\usepackage[unicode,colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Exact overlaps for nonhomogeneous diagonal self-affine measures},pdfauthor={Axel Hu}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ch}[1]{\chi(#1)}

\newcommand{\lean}[2]{\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/formal/DiagonalDimension/#1.lean}{\texttt{#2}}}
\title{\vspace{-11mm}Exact overlaps for nonhomogeneous\\diagonal self-affine measures}
\author{\normalsize Sponsored by Axel Hu\thanks{Axel Hu directed this project.
The original preprints were developed with Dot, an AI assistant.
OpenAI Codex prepared this integrated version. No human authorship is claimed.}}
\date{December 2026 \qquad\textnormal{Preprint}}
\begin{document}
\maketitle

\begin{abstract}
We prove the dimension formula for a diagonal self-affine Bernoulli measure
whose signed contraction lists distinguish the coordinates. The linear
part can depend on the letter. Exact overlaps enter through the entropy
rates of restricted affine maps. When each coordinate is free, the
dimension is the capped Lyapunov dimension. This removes homogeneity
from Rapaport's theorem for measures.

We give a proof using finite words up to the final passage to local
dimension. A rectangular Fourier estimate replaces a limit theorem for
small perturbations. A nested choice of entropy minimizers gives the
covering bound, while a change of weights on prefixes gives the matching
small-ball estimate. The proof is formalized in Lean, including the
almost sure limit and Hausdorff dimension statements.
\end{abstract}

\section{The formula}
Let $\A$ be a finite alphabet with probability vector $p$. Letters
are independent, of common law $p$. On $\R^d$, $d\ge1$, let
\[
       f_a(x)_i=b_{a,i}+r_{a,i}x_i,\qquad
       a\in\A,\quad i\in[d]:=\{1,\ldots,d\},\quad 0<|r_{a,i}|<1.
\]
All coordinates use the \emph{same} letter. Let $\mu$ be the probability
measure satisfying
\begin{equation}\label{fp}
              \mu=\sum_{a\in\A}p_a(f_a)_*\mu .
\end{equation}
We recall the construction and uniqueness in \S\ref{sec:balls}.
Use natural logarithms throughout. Write
\[
 h=-\sum_a p_a\log p_a,\quad
 \chi_i=-\sum_a p_a\log|r_{a,i}|,\quad
 \ch{S}=\sum_{i\in S}\chi_i,\qquad \chi_1\le\cdots\le\chi_d ,
\]
where $0\log0=0$. The coordinates have been reordered if necessary.

For a word $w$, let $f_w$ be the composition with the first letter
outermost, and write $f_w(x)=B_w+L_w x$, with multiplication coordinatewise.
For $S\subseteq[d]$ let $f_{w,S}$ be the resulting tuple of scalar
affine maps in the coordinates of $S$. For a random word $W_n$ of length
$n$, define
\[
 R(S)=\lim_{n\to\infty}\frac{H(f_{W_n,S})}{n}.
\]
This is the entropy of the \emph{map}, not of a choice of word for
that map. The limit exists by subadditivity under composition. Let
$[0]=\varnothing$.

\begin{thm}\label{main}
Suppose $p_a>0$ and the lists of signed ratios are pairwise distinct:
\begin{equation}\label{sep}
           i\ne j\ \Longrightarrow\;
           r_{a,i}\ne r_{a,j}\ \text{for some }a\in\A .
\end{equation}
Put
\begin{equation}\label{cut}
       s(S)=\min_{T\subseteq S}\{ R(T)+\ch{S\setminus T}\},
       \qquad D=\sum_{i=1}^d\frac{s([i])-s([i-1])}{\chi_i}.
\end{equation}
Then for $\mu$-almost every $z$,
\begin{equation}\label{conclusion}
 \lim_{\rho\downarrow0}
 \frac{\log\mu(\overline B_2(z,\rho))}{\log\rho}=D ,
\end{equation}
where the balls are closed Euclidean balls. Every set of positive
$\mu$-outer measure has Hausdorff dimension at least $D$, and a Borel
set of full measure has dimension $D$.
\end{thm}

No quantitative separation of distinct maps is needed. Neither the
absolute ratios nor the exponents need be distinct. The sum defining
$D$ telescopes within a group of equal exponents.

\begin{cor}\label{free}
Suppose in each individual coordinate the words of each common length
define distinct affine maps. Under the other hypotheses of
Theorem~\ref{main},
\[
        s(S)=\min\{h,\ch{S}\},\qquad D=\min\{d,\dim_L\},
\]
where for $m=\max\{0\le j\le d:\ch{[j]}\le h\}$,
\[
   \dim_L=
   \begin{cases}
        m+(h-\ch{[m]})/\chi_{m+1},&m<d,\\
        d h/\ch{[d]},&m=d.
   \end{cases}
\]
In particular the capped formula holds for \emph{any} probability
vector if the $\chi_i$ are distinct and each coordinate system has
no exact overlaps.
\end{cor}

\begin{proof}
For nonempty $T$ one has $R(T)=h$. Compare $T=S$ and
$T=\varnothing$ in \eqref{cut}; all other nonempty choices cost at
least $h$. Substitution yields the displayed formula, including when
$h$ is a partial sum of the $\chi_i$. For the last assertion discard
the letters of probability zero. This affects neither \eqref{fp} nor
$h$ nor the exponents. A pair of identical signed lists on the support
would give equal exponents.
\end{proof}

\paragraph{Context.}
The last assertion answers the question after Rapaport's
Theorem~1.2 \cite[p.~4]{R}: the common linear part in his theorem
for measures is unnecessary. His Theorem~1.1 for sets already
allows varying diagonal linear parts. For earlier results with
exponential separation see \cite{R0,Feng}. On the line, the
entropy-rate formula was proved by OpenAI \cite{O} and by Kittle and
Kogler \cite{KK}. We use the scalar threshold argument from the
latter work.

This article combines the diagonal theorem and examples of
\cite[Theorem~1.1]{DO} with the finite-scale proof of \cite{DD}.
The latter proof is tailored to diagonal maps. The more general
product formula of \cite[Theorem~1.2]{DO} uses invariant subspaces
in place of coordinate subsets. We make no claim of absolute
continuity even at full dimension.

\paragraph{Two coordinates.}
Write $R_i=R(\{i\})$, $R_{12}=R(\{1,2\})$ and $s_i=s([i])$.
For $\chi_1\le\chi_2$ and distinct signed lists, \eqref{cut} gives
\[
\begin{aligned}
  s_1&=\min\{\chi_1,R_1\},\\
  s_2&=\min\{\chi_1+\chi_2,\chi_1+R_2,\chi_2+R_1,R_{12}\},\\
  D&=s_1/\chi_1+(s_2-s_1)/\chi_2 .
\end{aligned}
\]
The term $\chi_1+R_2$ can be the unique minimum. Take
\[
 (x,y)\longmapsto (\tfrac23 x+a,\tfrac14 y+b),
 \qquad (a,b)\in\{0,1\}^2
\]
with independent fair digits at each step. Each coordinate identifies
two letters, but all $2^n$ digit strings in that coordinate have
distinct translations. Indeed, a nonzero difference polynomial with
coefficients in $\{0,\pm1\}$ cannot vanish at $2/3$ or $1/4$, by
the rational root test. Thus $R_1=R_2=\log 2$ and $R_{12}=2\log 2$.
As $\chi_1=\log(3/2)<\log 2<\chi_2=\log 4$, we get $s_1=\chi_1$,
$s_2=\chi_1+\log 2$ and $D=3/2$.

To see the role of signs, take the two equally likely maps
\[
 (x,y)\longmapsto (\tfrac23 x+a,-\tfrac23 y+a),\qquad a\in\{0,1\}.
\]
The same test applies at $2/3$ and $-2/3$. The absolute ratios and
exponents agree, yet Corollary~\ref{free} gives
$D=\log 2/\log(3/2)>1$. Change the second multiplier to $2/3$
and the measure lies on the diagonal. Its dimension is now one
by the one-dimensional case and the bi-Lipschitz embedding
$x\mapsto(x,x)$. This explains why \eqref{sep} matters.

\paragraph{Proof strategy.}
At the rectangular scale of a word, the entropy per letter is at most
the right side of the minimum in \eqref{cut}. We prove that if removal
of any one coordinate saves \emph{less} than its full scale cost, then
the entropy per letter is already $R(S)$. The key steps are:
\begin{enumerate}
\item A sum of sufficiently small independent perturbations, with
positive variance in some coordinate, forces entropy growth in that
case. A finite family of inverse word products allows us to test a
whole rectangle of frequencies (\S\ref{sec:noise}).
\item A gap to $R(S)$ would supply just such perturbations from
unresolved pieces of the past. We first prove a variance bound on
every path of scales (\S\ref{sec:path}), then resample disjoint
windows of a finite history (\S\ref{sec:past}).
\item For local dimension we stop charging each coordinate at a
deterministic block index. The same sequence of sets yields a
matching mass bound and covering count (\S\ref{sec:finite}).
\end{enumerate}
In particular we do not need a dimensionality theorem for projections
or a normal approximation. The only use of infinite words will be
to pass from finite affine laws to the measure itself.

\section{Natural rectangles}\label{sec:rect}
Let $\pi_S$ keep the coordinates in $S$ and set the rest to zero.
Set
\[
  X_w=\pi_S B_w,\qquad P_w=X_w/L_w,\qquad Q_w=\floor{P_w},
\]
with componentwise division and floors, \emph{including the signs}
of $L_w$. The set $S$ is usually fixed and suppressed. We write
$B_n,L_n,X_n,P_n,Q_n$ for the corresponding random variables on
a word of length $n$. Fix an integer $A\ge1$ with
$\|B_w\|_\infty\le A$ for all words; a geometric series suffices.
We use constants depending on the system and $d$, but independent
of word length. Define
\[
       E_S(n)=H(L_n,X_n),\qquad
       F_S(n)=H(Q_n\mid L_n).
\]
The entropy cost of retaining all of $L_n$ instead of the coordinates
in $S$ is at most $|\A|\log(n+1)$: record the letter counts. The
restricted map determines its translations and multipliers by
evaluation at $0$ and $1$. Thus $E_S(n)/n\to R(S)$ and
$F_S(n)\le E_S(n)\le nh$.

For a finite-valued perturbation $Z$ independent of the word let
\[
          N_S(n,Z)=H\left(\floor{(X_n+Z)/L_n}\ \middle|\ L_n\right).
\]
A fixed translate changes grid entropy by at most $d\log 2$, since
each translated cell meets at most two cells per coordinate and the
same holds in reverse. Hence $N_S(n,Z)\ge F_S(n)-d\log2$ by giving $Z$.

\begin{lem}\label{extension}
Writing $N=N_S$, $F=F_S$, one has, uniformly in $Z,m,n$,
\begin{align}
        N(m+n,Z)&\ge N(m,Z)+F(n)-C ,\label{ext1}\\
        N(m+n,Z)&\ge \sum_{|u|=m}p_u N(n,Z/L_u)-C .\label{ext2}
\end{align}
Here $p_u$ is the probability of the word $u$.
\end{lem}
\begin{proof}
Use independent words $u,v$ of lengths $m,n$. Condition further
on $L_u,L_v$, which together determine $L_{uv}$. The reading is
the floor of
\[
           \frac{(X_u+Z)/L_u+X_v}{L_v}.
\]
Given the two scales this determines $\floor{(X_u+Z)/L_u}$ up to
boundedly many choices, since $|L_{v,i}|\le1$ and $\|X_v\|_\infty\le A$.
This prefix label has conditional entropy $N(m,Z)$. For the remaining
entropy give $u,Z$ as well; the suffix reading is then a known
translate on each scale and costs at least $F(n)-d\log 2$. This proves
\eqref{ext1}. Instead, give only $u$ in addition to the two scales,
and remove the corresponding fixed translation. This gives
\eqref{ext2}.
\end{proof}

Consequently $F_S(n)-C$ is superadditive. There are limits
\[
    \sigma(S)=\lim_n F_S(n)/n,\qquad
    F_S(n)\le n\sigma(S)+C,\qquad E_S(n)\ge nR(S).
\]
The last inequality follows by subadditivity of the exact labels.
The bounded translation box has at most $(2A+3)/|L_{n,i}|$ cells
in coordinate $i$. Thus for $T\subseteq S$,
\begin{equation}\label{upper}
      \sigma(S)\le R(S),\qquad
      0\le\sigma(S)-\sigma(T)\le\ch{S\setminus T}.
\end{equation}
Call $S$ \emph{strict} when
\begin{equation}\label{strict}
   \sigma(S)<\sigma(S\setminus\{i\})+\chi_i\qquad(i\in S).
\end{equation}
We will show that strict sets satisfy $\sigma(S)=R(S)$.

\section{A finite perturbation test}\label{sec:noise}

For a real random variable $Y$ write $v(Y)=\E(Y-Y')^2$ for twice
its variance, using an independent copy $Y'$. For vectors set
$v_i(Y)=v(Y_i)$. All variables here have finite support.

\begin{prop}\label{growth}
Under \eqref{sep}, let $S$ be strict. There are $k\ge0$ and
$\delta>0$ with the following property. For every $v_0>0$ and all
sufficiently large $n$ there is $\eps>0$ such that
\begin{equation}\label{positive}
        N_S(n+k,Z)\ge F_S(n)+\delta n
\end{equation}
whenever $Z$ is a sum of independent vectors, each with support of
diameter at most $\eps$ in the maximum norm, and $v_j(Z)\ge v_0$
for some $j\in S$. The perturbations are independent of the word.
There is no restriction on their number.
\end{prop}

The order of quantifiers matters: $\eps$ can be extremely small
compared with the smallest rectangle at length $n$. We will be
able to supply the perturbations by going as far back in the
history as needed.

\subsection{Copies at inverse word scales}
For a deterministic vector $\ell$ with no zero coordinates let
\[
 H_\ell(Y)=H(\floor{Y/\ell}),\qquad
 \Delta_{\ell,T}(Y)=H_\ell(Y)-H_\ell(\pi_T Y).
\]
For independent $U,V_1,\ldots,V_b$ and $V=\sum V_i$,
\begin{align}
 H_\ell(V+U)&\ge H_\ell(\pi_T U)+\Delta_{\ell,T}(V)-O_d(1),
      \label{projineq}\\
 H_\ell(U+V)-H_\ell(U)
   &\le \sum_{i=1}^b\big(H_\ell(U+V_i)-H_\ell(U)\big)+O_{d,b}(1).
      \label{diminish}
\end{align}
Indeed, with integer-valued vectors and ordinary entropy the first
inequality follows by first reading $\pi_T(U+V)$ and then giving
$U$ for the remaining entropy. The second follows from diminishing
increments: $H(U+V_i)-H(U)=I(V_i;U+V_i)$, which cannot increase
after adding independent noise to the second argument. Apply these
integer versions to the floors of the individual vectors divided by
$\ell$. The carry in the sum of $b+1$ floors costs at most
$d\log(b+1)$ in either direction.

For each coordinate $i$ and each $j\ne i$, choose a letter
$a(i,j)$ separating the two signed ratios. The function on the
coordinate indices $l$ given by
\[
      \prod_{j\ne i}\left(r_{a(i,j),l}^{-1}
                              -r_{a(i,j),j}^{-1}\right)
\]
vanishes except at $i$, where it is nonzero. By expansion, the
vectors $L_w^{-1}$ for a finite set $\cB$ of words, possibly
including the empty word, span $\R^d$. In particular for some $c>0$
\begin{equation}\label{frame}
     \sum_{w\in\cB}\left(\sum_i x_i/L_{w,i}\right)^2
                   \ge c\sum_i x_i^2 \qquad (x\in\R^d).
\end{equation}
Fix this set and put $k=\max_{w\in\cB}|w|$. For independent
copies $Z^w$ of $Z$ define
\[
                   Z^*=\sum_{w\in\cB} Z^w/L_w .
\]
For $T\subseteq S$, conditioning on $L_n$ in
\eqref{projineq}--\eqref{diminish} gives
\begin{align}
 \E_{L_n}\Delta_{L_n,T}(Z^*)
   &\le F_S(n)-F_T(n)+O(1) \notag\\
   &\quad+\sum_{w\in\cB}\big(N_S(n,Z/L_w)-F_S(n)\big).
                                                     \label{total}
\end{align}
This sum is controlled by just one experiment with $Z$. Indeed, for
$w$ of length $m\le k$, use \eqref{ext2} and the lower bound
$N_S(n,Z/L_u)\ge F_S(n)-d\log2$ for the other words of length $m$.
By \eqref{ext1} we can also append $k-m$ letters at bounded loss.
It follows that
\[
   p_w\big(N_S(n,Z/L_w)-F_S(n)\big)
       \le N_S(n+k,Z)-F_S(n)+O(1).
\]
Substitution into \eqref{total}, with $K=\sum_{w\in\cB}1/p_w$, yields
\begin{equation}\label{price}
 \E_{L_n}\Delta_{L_n,T}(Z^*)\le
 F_S(n)-F_T(n)+K\big(N_S(n+k,Z)-F_S(n)\big)+O(1).
\end{equation}
Here $K$ and the bounded cost are independent of $n,Z$.

\subsection{A simultaneous rectangular Fourier estimate}
The point of the copies is that one can lower bound the entropy
\emph{remaining after projecting}, even if the original perturbation
is concentrated near a sloping line.

\begin{lem}\label{frameentropy}
For a fixed finite collection of scales $\ell$, all coordinates
nonzero, choose $\eps>0$ sufficiently small in terms of the scales
and the system. If $Z$ is a sum as in Proposition~\ref{growth} with
this diameter bound, then at any of those scales, for $j\notin T$
with $v_j(Z)>0$,
\begin{equation}\label{fineq}
   \Delta_{\ell,T}(Z^*)\ge
      \log\sqrt{v_j(Z)}-\log|\ell_j|-C .
\end{equation}
The constant $C$ does not depend on the scales, $Z$ or $\eps$.
\end{lem}
\begin{proof}
Write $s_i=\sqrt{v_i(Z)}$, $q_i=1+\floor{s_i/|\ell_i|}$, and
$Q=\prod_i q_i$. These widths satisfy
\[
 q_i|\ell_i|>s_i,\qquad q_i|\ell_i|\le2s_i\quad\text{if }q_i>1 .
\]
Put $D_0=4(d+1)$ and for $m\in\Z^d$ set
\[
                 t_i(m)=m_i/(D_0 q_i\ell_i).
\]
We use the characteristic function with phase $e^{\mathrm i t\cdot x}$,
without $2\pi$. If $|m_i|<q_i$ for all $i$, each frequency
$|t_i(m)|$ is at most $1/(D_0|\ell_i|)$. Choose $\eps$ so small that
every scalar phase $t(m)\cdot(Y/L_w)$ on one summand $Y$ of $Z$
has oscillation at most one, for every $w$ and every listed scale.
This choice is independent of the widths and of the number of summands.

For a real $U$ of oscillation at most one, the independent-copy
identity gives
\[
        |\E e^{\mathrm iU}|^2=\E\cos(U-U')
                      \le 1-c_1v(U)\le e^{-c_1 v(U)}
\]
with an absolute $c_1>0$. Multiply over summands and copies, using
additivity of $v$ under independent sums. By \eqref{frame} applied
to $x_i=t_i(m)(Z_i-Z'_i)$ and averaged,
\[
   \sum_{w\in\cB}v\big(t(m)\cdot (Z/L_w)\big)
          \ge c\sum_i t_i(m)^2s_i^2
          \ge c_2\sum_i m_i^2 .
\]
The last inequality uses $q_i>1$ whenever $m_i\ne0$. Hence for
some fixed $c_3>0$,
\begin{equation}\label{gaussian}
       |\E e^{\mathrm i t(m)\cdot Z^*}|\le e^{-c_3\sum_i m_i^2}.
\end{equation}

Let $\mathcal M=\prod_i\{0,\ldots,q_i-1\}$. For a corner $z$ of any
grid cell use the nonnegative kernel
\[
       \left|\sum_{m\in\mathcal M}
                 e^{\mathrm i t(m)\cdot(Z^*-z)}\right|^2 .
\]
In the cell all phases in the exponent have absolute value
at most $d/D_0$, so the kernel is at least $Q^2/4$. Its expectation
is at most $C Q$: expand the square, note that each difference
occurs at most $Q$ times, and sum \eqref{gaussian} over $\Z^d$.
Thus every grid atom has probability at most $C'/Q$, giving
$H_\ell(Z^*)\ge\log Q-O(1)$.

For the converse marginal bound, $v_i(Z^*)\le C s_i^2$ by independence
and the fixed finite family of inverse products. Therefore
\[
                   H(\floor{Z_i^*/\ell_i})\le\log q_i+O(1).
\]
For clarity, divide by $q_i$ first and take the floor. This integer
has bounded second moment about a suitable integer center: center
before flooring at the mean of the real variable. The entropy is
bounded by comparison with probabilities proportional to
$(1+|l|)^{-2}$ about that center, by the log-loss inequality.
The remainder modulo $q_i$ then costs at most $\log q_i$.
Subtract the marginal bounds over $T$ from the joint lower bound.
The result is at least $\log q_j-O(1)$, proving \eqref{fineq}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{growth}]
Use Lemma~\ref{frameentropy} for all possible $L_n$ and
$T=S\setminus\{j\}$. By \eqref{price},
\[
    F_{S\setminus\{j\}}(n)+n\chi_j-F_S(n)
       \le K\big(N_S(n+k,Z)-F_S(n)\big)+C-\log\sqrt{v_0}.
\]
For nonempty $S$, the left side divided by $n$ has a strictly positive
limit, uniformly over $j\in S$ by \eqref{strict}. This gives
\eqref{positive} with $\delta$ independent of $v_0$. The assertion
for the empty set is vacuous.
\end{proof}

\section{Unresolved variance along every scale path}\label{sec:path}

We next find perturbations inside the original word distribution.
The estimates in this section are deterministic in the future scales.

\subsection{Reduction to a fixed entropy surplus}
Suppose for a contradiction that $S$ is strict and
$\sigma(S)<R(S)$. Replacing letters by words of length $l$ multiplies
each $\chi_i$, $\sigma(T)$ and $R(T)$ by $l$, since block concatenation
has exactly the original law at multiples of $l$. The new single-letter
linear part has entropy at most $|\A|\log(l+1)$. For odd $l$,
\eqref{sep} persists by taking constant words; this detail matters when
only the signs differ. Choose $l$ sufficiently large and odd, and rename
the resulting system. We now have
\begin{equation}\label{surplus}
     \gamma=R(S)-\sigma(S)-H(r_{W_1})>0,\qquad
        1/M\le |r_{a,i}|\le 1/2
\end{equation}
for a fixed integer $M\ge2$. Here and below $r_{W_1}$ means the full
vector of ratios of one letter.

For a length-$n$ word $w$ call its sequence of individual linear parts
$U(w)$ its \emph{colors}. All prefixes and suffixes have known scales
given $U$. For $Y=P_{W_n}$ we have
\begin{equation}\label{excess}
       H(Y\mid U)-H(\floor{Y/\eps}\mid U)\ge n\gamma-C_\eps
                       \qquad(\eps>0).
\end{equation}
Indeed $U,Y$ determine $(L_n,X_n)$, while $H(U)=nH(r_{W_1})$.
The unit grid given $U$ costs at most $F_S(n)$, and refining it to
the indicated mesh costs a bounded amount for fixed $\eps$.

A scale path consists of vectors $\ell_j$ with $\ell_0=\mathbf1$ and
$1/M\le|\ell_{j+1,i}/\ell_{j,i}|\le1/2$ for every $i,j$.
Fix $\eps>0$. On each color fiber, with its conditional law $\lambda$,
put
\[
                     Y_j(w)=P_w/(\eps\ell_j).
\]
A partition at step $j$ is admissible if in each cell every coordinate
of $Y_j$ has diameter at most one. For such a partition $\mathcal P$ let
\[
 V_j(\mathcal P)=\sum_{C\in\mathcal P}\lambda(C)
                   \sum_i v_i(Y_j\mid C),\qquad
 V_j^*=\max_{\mathcal P} V_j(\mathcal P).
\]
The maximum exists because the fiber is finite. Choose an attaining
partition as a function only of the fiber, $\eps$ and the current
scale $\ell_j$. Define
\[
 Z(n,\ell_j,w)=\sum_i v_i(Y_j\mid C_w),\qquad
             \Phi_n(\ell_j)=\E_{W_n} Z(n,\ell_j,W_n),
\]
where $C_w$ is the chosen cell in the color fiber of $w$. Thus
$0\le Z\le d$ and $\Phi_n(\ell_j)=\E_U V_j^*$. The dependence on
$\eps$ is suppressed. It is essential that the chosen partition need
not depend on the route to the current scale.

\begin{prop}\label{path}
Under \eqref{surplus} there are constants $c,C>0$ such that for every
$\eps>0$, every sufficiently large $n$ depending on $\eps$, every
sufficiently large $H$ depending on $n,\eps$, and \emph{every} path,
\begin{equation}\label{pathineq}
                 cn\le\sum_{j=0}^{H-1}\Phi_n(\ell_j)\le Cn .
\end{equation}
The upper bound holds for all $n,H$.
\end{prop}

\subsection{Comparing paired distances and squares}
For a scalar $X$ put $D_1(X)=\E|X-X'|$ for an independent copy $X'$.
For an admissible partition $\mathcal P$ write
\[
    D_j(\mathcal P)=\sum_{C\in\mathcal P}\lambda(C)
                          \sum_i D_1(Y_{j,i}\mid C).
\]
For \emph{any} admissible partitions $\mathcal P_j$ and $H$, on a
single fiber we claim
\begin{align}
       \sum_{j<H}V_j^*&\le C_d H(\lambda),\label{Vup}\\
       \sum_{j<H}D_j(\mathcal P_j)
              &\le \alpha H(\lambda)+C_{d,\alpha}\sum_{j<H} V_j^*
                      \qquad(\alpha>0).\label{trade}
\end{align}
Here $H(\lambda)$ is the entropy of the sampled word in the fiber.
We give the scale argument, a version of the ball estimate in
\cite{AO}.

In a single coordinate use the pseudodistances
$d_j(x,y)=|Y_{j,i}(x)-Y_{j,i}(y)|$. They at least double at each
step. Sample a cell of $\mathcal P_j$ by its mass and two independent
points in that cell. Write $D_j'$ for the resulting distance, at most
one. Both marginals are $\lambda$. For a support point $x$, write
$B_j(x,r)$ for a closed ball in this pseudodistance. For $0<r\le1$,
\[
     \sum_{j<H}\log
        \frac{\lambda B_j(x,2)}{\lambda B_j(x,r/2)}
           \le \lceil\log_2(4/r)\rceil\,(-\log\lambda\{x\}).
\]
In fact the large ball at the later time is contained in the earlier
small ball after that many steps; telescope on residue classes. When
$D_j'>r$ the small balls are disjoint and both are in each large
ball. One of the log ratios is at least $\log 2$. Using the two
marginals, we obtain
\[
             \sum_{j<H}\pr(D_j'>r)
                  \le C(1+\log(1/r)) H(\lambda).
\]
Integration gives a bound for the sum of first moments, hence for
second moments. Use the maximizing partitions and sum over coordinates
to get \eqref{Vup}. For arbitrary partitions, integrate only up to
$r_0$ and bound the part above $r_0$ by the second moment divided
by $r_0$. Taking $r_0$ small gives \eqref{trade}. No nesting of the
maximizers is required.

\subsection{A threshold estimate}
We include the finite scalar estimate from the argument of
Kittle and Kogler \cite[Lemma~2.2]{KK}, as in \cite{RA}. For
independent, finitely supported real variables $X,Y$,
\begin{equation}\label{threshold}
  \int_{\R} H(\ind_{\{X\le a\}}\mid X+Y)\,da
             \le36\sqrt{D_1(X)D_1(Y)}.
\end{equation}
To see this, write $F_X(t)=\pr(X\le t)$ and $T_X(u)=\pr(X'> X+u)$.
For $u>0$ let $Z=F_X(X+u)$. We have $\pr(Z\le v)\le v$ on $[0,1]$
and $\E(1-Z)=T_X(u)$. Consequently
\[
                 \E\sqrt{(1-Z)/Z}\le6\sqrt{T_X(u)} .
\]
Indeed on $Z\ge1/2$ use Cauchy--Schwarz. On $Z<1/2$, an event of
probability $e\le 2T_X(u)$, the integral of $Z^{-1/2}$ is at most
$\int_0^e v^{-1/2}\,dv=2\sqrt e$ by the quantile bound.

Given $s=X+Y$, predict the event $X\le a$ and its complement with
probabilities proportional to
\[
          F_X(a)(1-F_Y(s-a)),\qquad (1-F_X(a))F_Y(s-a).
\]
Apart from finitely many thresholds, the observed event has positive
weight. The expected log loss bounds conditional entropy from above.
For each realization split the integral about $a=X$. On the side
$a=X+u$ the loss is
\[
       \log\left(1+
             \frac{1-F_X(X+u)}{F_X(X+u)}
             \frac{F_Y(Y-u)}{1-F_Y(Y-u)}
          \right).
\]
Using $\log(1+t)\le\sqrt t$, independence and the bound above for
$X$ and $-Y$, its expectation is at most
$36\sqrt{T_X(u)T_Y(u)}$ for almost all $u>0$. Reflection gives the
same estimate for the other side. Integrate using Cauchy--Schwarz
and $\int_0^\infty T_X(u)\,du=D_1(X)/2$ to get \eqref{threshold}.

\subsection{An auxiliary sequence of refinements}
Work on one fixed color fiber. Draw $m$ independent words there,
and let $Y^{(1)},\ldots,Y^{(m)}$ denote the corresponding values of
$P$. Record their exact sum $\Sigma$. Its entropy satisfies
\begin{equation}\label{sumcode}
             H(\Sigma)\le n|\A|\log(m+1).
\end{equation}
Indeed $P_w$ is a sum of contributions $\pi_S b_{w_l}$ divided by
the product of ratios from position $l$ through the end, inclusive.
These divisors are common to all copies. At every position record
the multiplicity of each letter over the copies.

For a partition $\mathcal P$ let $\mathcal P^{(m)}$ denote the list
of its $m$ cell labels. Start with $\mathcal P_0$ given by
$\floor{Y/\eps}$. Given an admissible $\mathcal P_j$, one can choose
a refining partition $\mathcal P_{j+1}$ admissible at the next scale,
such that
\begin{equation}\label{refinement}
   H(\mathcal P_{j+1}^{(m)},\Sigma)
     \le H(\mathcal P_j^{(m)},\Sigma)+C_{m,M}D_j(\mathcal P_j).
\end{equation}
Here the same refinement is used on every copy. For each cell $C$
choose a representative $x_C$ and form
\[
             T_i(x)=M\big(Y_{j,i}(x)-Y_{j,i}(x_C)+1\big)\in[0,2M]
                              \quad(x\in C).
\]
Use all tests $T_i(x)-l\le\theta$ for $0\le l\le2M$ integral and
all $i$, with a single common $\theta\in[0,1]$. The new cells have
$T_i$-diameter at most one, so the next $Y_{j+1,i}$-diameter is at
most one.

To bound the cost, condition on the list of old cells, \emph{before}
conditioning on $\Sigma$. The copies in these cells are independent.
For a given axis $i$ and threshold index $l$, the sum of the
$T_i-l$ across copies is known from the old cells and $\Sigma$.
In the conditional entropy of a single test we can thus replace
$\Sigma$ by this scalar sum for an upper bound. Apply
\eqref{threshold} to one copy and the sum of all the others. The
dispersion of the latter is at most the sum of their dispersions,
and $\sqrt{uv}\le u+v$. Thus the integrated cost of this test is
bounded by $36M$ times the sum over copies of their conditional
dispersions in $Y_{j,i}$. Sum over tests and copies and average
over old cell lists. By nonnegativity the integral on $[0,1]$ is
no larger than on the line. A common choice of $\theta$ gives
\eqref{refinement}, for instance with $C_{m,M}=36m^2 M(2M+1)$.

For sufficiently large $H$ the terminal partition reads $P$ exactly:
the finite set of distinct values separates in at least one
coordinate after expansion by $2^H/\eps$. This choice is uniform
over paths and over the finitely many color fibers, with no estimate
on how large $H$ must be. Summing \eqref{refinement} and applying
\eqref{trade} gives, in the current fiber,
\begin{align}
 m\big(H(Y)-H(\floor{Y/\eps})\big)
     &\le H(\Sigma)+C_{m,M}
           \left(\alpha H(\lambda)+C_{d,\alpha}\sum_{j<H}V_j^*\right).
                                                        \label{ladder}
\end{align}
The auxiliary partitions in this proof can use the whole path;
only the maxima on the right will be used for sampling.

\begin{proof}[Proof of Proposition~\ref{path}]
Average \eqref{ladder} over the colors. By \eqref{excess} and
\eqref{sumcode}, since $H(\lambda)\le n\log|\A|$,
\[
 m(n\gamma-C_\eps)
  \le n|\A|\log(m+1)+C_{m,M}
        \left(\alpha n\log|\A|+C_{d,\alpha}\sum_{j<H}\Phi_n(\ell_j)\right).
\]
First choose $m$ large so the first term on the right is at most
$mn\gamma/4$. Then choose $\alpha>0$ so the first term within the
parentheses, with its coefficient, costs at most $mn\gamma/4$.
For fixed $\eps$, take $n$ large enough to absorb $mC_\eps$ and
then $H$ large enough to recover the exact values. This gives the
lower bound with a constant independent of $\eps$. The upper bound
is \eqref{Vup} averaged over colors.
\end{proof}

\section{Resampling disjoint windows of the past}\label{sec:past}

Consider an ordinary word $x$ of length $t$, measuring ages backwards
from its end. A window of length $n$ at age $j$ is the block of $n$
letters immediately preceding the final $j$ letters. In the factorization
$x=u v w$ with $|v|=n$, $|w|=j$, these words are still in their original
order. Set
\[
      \ell_j(x)=L_w,\qquad Z_j(x)=Z(n,\ell_j(x),v).
\]
The final $j$ letters determine the scale; the window itself is
independent of them. Let $\mathcal F_j$ denote the information of
those $j$ letters. Then $Z_j$ is $\mathcal F_{j+n}$-measurable and
\begin{equation}\label{pathmean}
         \E(Z_j\mid\mathcal F_j)=\Phi_n(\ell_j(x)).
\end{equation}
The scales form an initial segment of an admissible path.

\begin{lem}\label{packet}
Under \eqref{surplus} there is an $\eta>0$ such that for every
$\eps>0$ with $d\eps^2\le1$ and all sufficiently large $t$, there is
a fixed family of disjoint windows of the length-$t$ word for which
\[
              \pr\left(\eps^2\sum_{\text{windows}} Z_j\ge1\right)
                   \ge\eta.
\]
Window lengths may vary.
\end{lem}
\begin{proof}
First build one band starting at a prescribed age $a$. Take $n$ large
enough for Proposition~\ref{path} and for $da\le cn/2$. Choose $H>a$
sufficiently large in that proposition, with $H-a$ a multiple of $n$.
Use ages $a\le j<H$ and $t\ge H+n$. On every history,
\[
        cn/2\le\sum_{a\le j<H}\Phi_n(\ell_j(x))\le Cn ,
\]
since the omitted ages cost at most $da$. Taking expectations in
\eqref{pathmean} gives the same bounds on the expected total score.
In addition, for $a\le j<H$,
\begin{equation}\label{second}
     \sum_{j+n\le l<H}\E(Z_l\mid\mathcal F_{j+n})\le Cn .
\end{equation}
Indeed by the tower property the left side is the conditional
expectation of the sum of the corresponding $\Phi_n(\ell_l(x))$,
which is bounded on every path.

Divide the ages into successive chunks of length $n$, choose one
parity of chunks by a fair coin, and select one uniform age in each
retained chunk independently. Make all choices independently of the
word. The selected windows are disjoint. A given age is selected with
probability $1/(2n)$, and distinct ages are selected jointly with
probability at most $1/n^2$ and only at distance at least $n$.
For the selected score $Z_*$ this gives
\[
       \E Z_*\ge c/4,\qquad
       \E Z_*^2\le d C/2+2C^2=:C_0 .
\]
For the diagonal terms use $Z_j^2\le dZ_j$. For the others, multiply
\eqref{second} by $Z_j$, take expectations, sum and use the upper
bound $Cn$ on the expected total.

Construct $b$ bands successively, taking the start of each beyond the
last window of the previous bands. This remains possible because
$n$ can be chosen anew in each band. For the sum $Z_{\rm all}$ over
their selected windows,
\[
     \E Z_{\rm all}\ge bc/4,\qquad
     \E Z_{\rm all}^2\le b^2C_0,\qquad
     \pr(Z_{\rm all}\ge bc/8)\ge (c/8)^2/C_0=:\eta .
\]
Both latter bounds use Cauchy--Schwarz, not independence of the
bands. Take $b$ with $\eps^2bc/8\ge1$. For each sufficiently large
$t$, average out the choices to fix one schedule with at least this
success probability.
\end{proof}

\subsection{The replacement law}
For a scheduled window $x=u v w$, let $\widetilde v$ be a fresh
sample of a length-$|v|$ word conditioned on the same colors and the
same chosen cell as $v$ at scale $L_w$. The update $v\mapsto\widetilde v$
preserves the word law: given the outside letters, it is resampling
in a partition of the window. It also preserves \emph{all} letter
colors and hence all scales. The other scheduled windows are
disjoint, so their words and their partitions are unchanged. The
current window stays in its cell, preserving its own score as well.

Give each scheduled window weight $\eps^2Z_j\le1$. If the total is at
least one, retain windows in a fixed order through the first crossing
of one. Their total is between one and two. Otherwise retain none.
The decision is unchanged by every update. Thus updating just the
retained windows also preserves the law. More explicitly, for a
single update the event on which it is enabled is a union of its
resampling cells with outside letters given. Replacing on that event
and doing nothing elsewhere preserves the conditional law. Compose
these updates; since their sampling laws are unchanged by updates
of the other windows, one may draw all proposals independently
given the original $x$.

The normalized translation satisfies $P_{uv}=P_u/L_v+P_v$.
The increment from the displayed window is therefore exactly
\[
                 (P_{\widetilde v}-P_v)/L_w .
\]
Given $x$, let $Z_x$ be the sum of these increments for the retained
windows. The preceding facts give the following identity in law,
where the right side uses the additional samples:
\begin{equation}\label{mixture}
                   (L_t,P_t)\ \overset{\rm law}=
                   (L_x,P_x+Z_x), \qquad x\sim W_t.
\end{equation}
Each summand has conditional support of diameter at most $\eps$ by
admissibility of the partition of $P_v/(\eps L_w)$. The sum of its
paired coordinate variances is precisely $\eps^2Z_j(x)$. It follows
that
\begin{equation}\label{bounds}
   \sum_i v_i(Z_x)\le2\quad\text{for every }x,\qquad
   \pr_x\big(\exists i\in S:\ v_i(Z_x)\ge 1/(d+1)\big)\ge\eta .
\end{equation}
These variances are for fixed $x$. On success their sum is at least
one and coordinates outside $S$ are zero.

\subsection{Recovering the cost of the prefix}
We claim that for any fresh length $l$,
\begin{equation}\label{fee}
       F_S(t+l)\ge F_S(t)+\E_x N_S(l,Z_x)-C .
\end{equation}
The cost $C$ is independent even of $\eps$, $t$ and the schedule.
In particular there is no cost proportional to the number of windows.

To see this, take independent prefix and suffix words of lengths
$t,l$. With the suffix variables denoted by $X_l,L_l$ put
\[
             G=\floor{(P_t+X_l)/L_l}.
\]
As in Lemma~\ref{extension}, condition on the two multipliers rather
than their product. Given them, $G$ recovers $\floor{P_t}$ up to
bounded ambiguity, whence
\[
     F_S(t+l)\ge F_S(t)+H(G\mid L_t,L_l,\floor{P_t})-C_1 .
\]
Use \eqref{mixture} in the last conditional entropy and now give
$x$. For each $x$, the extra conditioning on $\floor{P_x+Z_x}$
costs at most its entropy. This is bounded uniformly by
\eqref{bounds} and the integer second-moment estimate used in
Lemma~\ref{frameentropy}. With this label dropped and $L_l$ given,
$P_x$ merely translates the grid, at a further bounded cost.
This proves \eqref{fee}.

\begin{prop}\label{saturation}
Under \eqref{sep}, $\sigma(S)=R(S)$ for every strict set $S$.
Consequently $\sigma(S)=s(S)$ for \emph{every} coordinate set.
\end{prop}
\begin{proof}
Continue the contradiction under \eqref{surplus}. Apply
Proposition~\ref{growth} with $v_0=1/(d+1)$ to any sufficiently
large $n$. Reduce the resulting $\eps$ so $d\eps^2\le1$, then use
Lemma~\ref{packet} for every sufficiently large $t$. On the event
in \eqref{bounds} we have $N_S(n+k,Z_x)\ge F_S(n)+\delta n$.
Everywhere else $N_S(n+k,Z_x)\ge F_S(n)-O(1)$ by
\eqref{ext1} and the fixed-translate bound. Hence \eqref{fee} gives
\[
       F_S(t+n+k)\ge F_S(t)+F_S(n)+\eta\delta n-C_2 .
\]
For fixed $n$, iterate from any admissible $t$ and use the limiting
slope of $F_S$. This yields
$(n+k)\sigma(S)\ge F_S(n)+\eta\delta n-C_2$, impossible as
$n\to\infty$. The possible dependence of the starting $t$ on $n$
has disappeared. The blocking reduction therefore proves the first
assertion for the original system.

By \eqref{upper} we always have $\sigma(S)\le s(S)$. For a strict
set equality follows by using $T=S$ in \eqref{cut}. Otherwise for
some $i\in S$,
$\sigma(S)=\sigma(S\setminus\{i\})+\chi_i$. An attaining choice for
the smaller set supplies equality by induction, starting at the
empty set.
\end{proof}

\section{Mass and covering bounds at a common radius}\label{sec:finite}

We return to the original alphabet. Now that the natural rates are
known, the local dimension proof uses two different observations of
a large letter block. The first is a grid cell, the second a tuple
of exact maps. We explain why their total prices match, even though
different coordinates run for different numbers of blocks.

\subsection{Nested minimizers}
The function $R$ is submodular:
\[
            R(T\cap T')+R(T\cup T')\le R(T)+R(T').
\]
For fixed $n$ this is entropy submodularity for the tuple of
restricted maps; divide by $n$ and take limits. Hence
$g(T)=R(T)-\ch{T}$ is submodular too. For each $S$ choose a subset
$J(S)$ of least cardinality among the minimizers of $g$ on subsets
of $S$. If $S\subseteq S'$ and $Y$ minimizes on subsets of $S'$,
then $J(S)\cap Y$ minimizes on subsets of $S$: use submodularity
and compare $J(S)\cup Y$ with $Y$. Minimal cardinality gives
$J(S)\subseteq Y$. In particular $J(S)$ is unique and
\begin{equation}\label{nested}
          J(S)\subseteq J(S')\quad(S\subseteq S'),\qquad
          s(S)=R(J(S))+\ch{S\setminus J(S)} .
\end{equation}

\subsection{Deterministic times}
Set $\Delta_i=s([i])-s([i-1])$, so $0\le\Delta_i\le\chi_i$.
Fix $a<D<b$. For a large positive integer $L$ put
\[
    u_i=\floor{L/\chi_i},\quad U=\sum_i u_i\Delta_i,
      \qquad V=\sum_i(2+\chi_i).
\]
As $LD-\sum_i\Delta_i\le U\le LD$, choose $L$ so that
\begin{equation}\label{margin}
      (L+1)a<U-3,\qquad U+V+2<(L+1)b .
\end{equation}
Choose an integer $M$ with $M\chi_i\ge L+2$ for all $i$, so
$M\ge u_i$. Then fix a positive block length $l$ so large that
for all $S,T\subseteq[d]$,
\begin{equation}\label{largeblock}
 \begin{split}
       F_S(l)&\ge l(s(S)-1/M),\qquad E_T(l)\le l(R(T)+1/M),\\
       l&\ge M d\log(4A+3).
 \end{split}
\end{equation}
This is possible by Proposition~\ref{saturation}. The same bound $A$
on translations works after grouping.

For each $n\ge1$ read $nM$ independent blocks $w_j$ of length $l$,
numbered from $j=0$. Use the radius and schedule
\begin{equation}\label{schedule}
  r=nl(L+1),\quad \rho=e^{-r},\qquad
  S_j=\{i:j<nu_i\},\quad T_j=J(S_j),\quad
  v_i=\#\{j:i\in T_j\}.
\end{equation}
Both sequences of sets are decreasing. Each $S_j$ is an initial
segment in Lyapunov order. Telescoping within each such segment
and then using \eqref{nested} gives
\begin{equation}\label{match}
       \sum_j s(S_j)=nU,\qquad
       \sum_j R(T_j)=nU-\sum_i(nu_i-v_i)\chi_i .
\end{equation}

\subsection{A typical family}
Write $x=w_0\cdots w_{nM-1}$. On block $j$ observe
\[
    Q_j=\floor{\pi_{S_j}B_{w_j}/L_{w_j}},\qquad
                K_j=(L_{w_j},\pi_{T_j} B_{w_j}).
\]
Let $I_j$ be minus the log of the conditional probability of the
observed $Q_j$ given $L_{w_j}$, and let $J_j'$ be minus the log of
the probability of the observed $K_j$. Their means are $F_{S_j}(l)$
and $E_{T_j}(l)$. Call the word good when
\begin{align}
   \sum_j I_j&\ge\sum_j F_{S_j}(l)-nl,\qquad
   \sum_j J_j'\le\sum_j E_{T_j}(l)+nl,\label{info}\\
 \left|\sum_{j<m} -\log|L_{w_j,i}|-ml\chi_i\right|
            &\le nl\qquad
                (i\in[d],\ m\in\{nu_i,v_i,nM\}).\label{scales}
\end{align}
The failure probability is $O(1/n)$: each test is a sum of at
most $nM$ independent bounded variables, with bounds uniform in
$n$ as there are only finitely many possible block observables.
Use Chebyshev's inequality and a union bound. From now on all
implied constants may depend on the fixed choices $L,M,l$.

For a good word all final multipliers have modulus at most $\rho$.
Moreover if $i\in S_j$, the modulus of the product in coordinate
$i$ through block $j$, inclusive, is at least $\rho$. Indeed the
negative log at $nu_i$ is at most $nl(u_i\chi_i+1)\le r$, and
increments are nonnegative.

\begin{prop}\label{finite}
For any $z\in\R^d$ the good words satisfy
\begin{equation}\label{mass}
  \pr\big(x\text{ good},\ \|B_x-z\|_\infty\le (A+1)\rho\big)
                          \le \exp\{-nl(U-3)\}.
\end{equation}
The number of occupied anchor cells satisfies
\begin{equation}\label{count}
   \#\{\floor{B_x/\rho}: x\text{ good}\}
                       \le (4A+3)^d\exp\{nl(U+V+2)\}.
\end{equation}
\end{prop}

\begin{proof}
For \eqref{mass}, at position $j$ fix a prefix $u$ of whole blocks
and a current linear part $\lambda=L_{w_j}$. If the current block
can be completed to a word counted on the left, then for $i\in S_j$
\[
   \left|\frac{B_{w_j,i}}{\lambda_i}
               -\frac{z_i-B_{u,i}}{L_{u,i}\lambda_i}\right|
                 \le 2A+1.
\]
This follows by writing the translation of the entire word and
using the lower bound on the product through the current block.
Thus at most $(4A+3)^d$ grid labels $Q_j$ are possible for fixed
$u,\lambda$. There could be many more actual blocks.

Give each possible block its probability multiplied by $e^{I_j}$.
For one fixed pair $(\lambda,Q_j)$ the sum of these weights over
\emph{all} blocks with that pair is $\pr(L_{w_j}=\lambda)$. Hence
at every prefix the weight sum over admissible next blocks is at
most $(4A+3)^d$, after summing over $\lambda$. The sum of the products
of weights along the relevant words is at most $(4A+3)^{dnM}$ by
induction. By \eqref{info}, \eqref{largeblock} and \eqref{match},
the log of the factor introduced on a good word is at least
$nl(U-2)$. The total log overhead is at most $nl$, giving
\eqref{mass}.

For \eqref{count}, the number of possible lists $(K_j)_j$ on good
words is at most $\exp\{\sum_j E_{T_j}(l)+nl\}$: each such list
has probability at least the reciprocal by independence and
\eqref{info}. For a fixed list the first $v_i$ scalar maps in
coordinate $i$ are known, by nesting. The remaining translations
contribute a range of diameter at most
\[
                    2A\exp\{-l\chi_i v_i+nl\}
\]
to coordinate $i$ of the anchor $B_x$, by \eqref{scales}. Thus per
list the number of grid cells is at most
\[
             (4A+3)^d\exp\left\{\sum_i(r+nl-l\chi_i v_i)\right\};
\]
each exponent inside the sum is nonnegative because $v_i\le nu_i$.
Combining the two costs and using \eqref{largeblock} and
\eqref{match}, the exponent besides the constant is at most
\[
 \begin{split}
    l\sum_j R(T_j)+2nl+\sum_i(r+nl-l\chi_i v_i)
       &= nl\left(U+2+\sum_i(L+2-u_i\chi_i)\right)\\
       &\le nl(U+V+2).
 \end{split}
\]
This is \eqref{count}. The $v_i$ have canceled: paying for the exact
map until a coordinate exits costs precisely the amount saved in its
final grid description.
\end{proof}

\section{The measure and its local dimension}\label{sec:balls}

On the countable product with the iid letter law define
$\Pi(\omega)=\lim_{n}B_{\omega_{[0,n)}}$. A common contraction
factor less than one and the bound $A$ give convergence for every
$\omega$. The limit is measurable, and for every prefix $x$ of
$\omega$ it satisfies
\begin{equation}\label{tube}
                    |\Pi(\omega)_i-B_{x,i}|\le A|L_{x,i}|.
\end{equation}
The law of $\Pi$ solves \eqref{fp} by splitting off the first letter.
Conversely, for any probability measure satisfying \eqref{fp},
iterate the equation and test against a bounded continuous function.
For every starting point $z$, $f_{\omega_{[0,n)}}(z)$ converges to
$\Pi(\omega)$. Apply bounded convergence first in $\omega$ and then
in $z$ under the purported fixed point. This proves uniqueness without
assuming a bounded support for that fixed point.

For any set $E$, its $\mu$-outer measure is bounded by the sum of
the probabilities of the words of a given length whose closed
rectangles \eqref{tube} meet $E$. Indeed, take the complement of the
finite union of all the rectangles disjoint from $E$. This Borel set
contains $E$ and its inverse image under $\Pi$ lies in the union of
the prefix events for rectangles meeting $E$. This also applies to the grouped
words in \S\ref{sec:finite}.

Write $B(z,\rho)$ for the open maximum-norm ball. With $a<D<b$ and
the choices there, call a point heavy if
$\mu(B(z,\rho))>e^{-ar}$. A heavy point in a good prefix rectangle
forces $\mu(B(B_x,(A+1)\rho))>e^{-ar}$. The outer mass of heavy
points is at most
\begin{align*}
  O(1/n)+e^{ar}\sum_{x\ \mathrm{good}}p_x\,
                        \mu(B(B_x,(A+1)\rho))
       &\le O(1/n)+\exp\{ar-nl(U-3)\}.
\end{align*}
The inequality integrates the finite weighted overlap bound
\eqref{mass} over the center. This step is needed because
\eqref{mass} was proved only for the good part of the word law.

Call a point light if $\mu(B(z,(2A+2)\rho))< e^{-br}$. Within one
anchor cell the union of the good prefix rectangles has diameter
at most $(2A+1)\rho$. If a light point lies there, a ball centered
at that point covers the entire union and has mass less than
$e^{-br}$. Light points outside all good rectangles have outer
mass $O(1/n)$ by the prefix bound. Thus by \eqref{count} the outer
mass of light points is at most
\[
               O(1/n)+(4A+3)^d\exp\{nl(U+V+2)-br\}.
\]

By \eqref{margin} these two error bounds are summable along $n=N^2$.
By Borel--Cantelli, almost surely for all sufficiently large $N$,
\[
        \mu(B(z,\rho))\le e^{-ar},\qquad
        \mu(B(z,(2A+2)\rho))\ge e^{-br}.
\]
The successive logarithmic depths $N^2l(L+1)$ have ratio tending
to one. Monotonicity of ball mass interpolates the two bounds to
give lower local dimension at least $a$ and upper local dimension
at most $b$; fixed dilations make no difference. Take a countable
sequence of brackets shrinking to $D$. The open maximum-norm
balls at radii $\rho/(d+1)$ and $2\rho$ sandwich the closed
Euclidean ball of radius $\rho$. This proves \eqref{conclusion}.

For completeness, the Hausdorff dimension assertions also follow
directly. At regular points, for $0<q<D$ the bound
$\mu(B(z,\rho))\le\rho^q$ holds for all sufficiently small radii.
In any set of positive outer measure some subset of positive outer
measure admits a uniform radius threshold, by countable subadditivity.
Any sufficiently fine countable cover then has sum of $q$-powers of
diameters bounded below by that outer measure: center a ball on the
subset in each nonempty intersection and approach the diameter from
above. This proves the lower bound, also trivial for $D=0$.

For $q>D$ use $\mu(B(z,\rho))\ge\rho^q$ instead. On each piece
with uniform threshold take a maximal disjoint family of such
radius-$\rho$ balls. Its size is at most $\rho^{-q}$, and the
doubled balls cover the piece. The sum of $q$-powers of diameters
is at most $4^q$ at arbitrarily small scales. Thus each piece has
dimension at most $q$, and so does their countable union. Take
$q\downarrow D$ and a Borel conull subset of the regular points
to finish the proof of Theorem~\ref{main}.

\section{Formalization guide}\label{sec:formal}
The Lean 4 library \texttt{DiagonalDimension} proves
Theorem~\ref{main} and Corollary~\ref{free} from their stated hypotheses.
It uses Mathlib and finite estimates from this repository. In particular,
the entropy limits and the local and Hausdorff dimension formulas are
conclusions, not assumptions. Key proofs:
\begin{itemize}\setlength{\itemsep}{2pt}
\item \lean{RateLimit}{RateLimit} and
\lean{Diagonal}{Diagonal} identify the two finite-word entropy rates.
\lean{Growth}{Growth} proves Proposition~\ref{growth};
\lean{Frame}{Frame}, \lean{Mild}{Mild} and
\lean{Deficit}{Deficit} contain the inverse-word and Fourier estimates.
\item \lean{Credit}{Credit} and \lean{Bank}{Bank} give the path bounds.
The scalar test is proved in
\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/formal/RealOverlap/TestArea.lean}{\texttt{RealOverlap.TestArea}}.
The paired-distance estimate is in
\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/formal/AffineOverlap/Dispersion.lean}{\texttt{AffineOverlap.Dispersion}}.
\item \lean{Schedule}{Schedule} supplies the hypotheses for the finite
selection estimate of
\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/formal/DiagonalOverlap/Slots.lean}{\texttt{DiagonalOverlap.Slots}}.
The replacement and entropy arguments are in
\lean{PacketAction}{PacketAction} and \lean{PacketFee}{PacketFee}.
\lean{ExactStrict}{ExactStrict} and \lean{ProjectionRate}{ProjectionRate}
prove Proposition~\ref{saturation}.
\item \lean{Nested}{Nested}, \lean{Tilted}{Tilted} and
\lean{FiniteDimensions}{FiniteDimensions} give the nested minimizers
and the finite mass and covering estimates.
\lean{LocalLaw}{LocalLaw} proves the local limit from a prefix
coupling; \lean{SelfAffine}{SelfAffine} supplies this coupling for
the coding measure. \lean{FixedPoint}{FixedPoint} and
\lean{Uniqueness}{Uniqueness} prove the characterization \eqref{fp}.
\item \lean{Diagonal}{Diagonal},
\lean{Euclidean}{Euclidean} and
\lean{HausdorffDimension}{HausdorffDimension} give the conclusions
of Theorem~\ref{main}. The Hausdorff dimension is written in the
standard maximum metric on the finite product, bi-Lipschitz equivalent
to the Euclidean metric. The local limit is given for both open
maximum-norm and closed Euclidean balls.
\end{itemize}
The fixed-point version allowing zero weights is in
\lean{Rapaport}{Rapaport}. An additional
\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/diagonal-dimension/Statement.lean}{\texttt{Statement.lean}}
expresses that corollary using only standard mathematical objects in
its hypotheses and conclusion. There the no-overlap hypothesis is
injectivity on all finite lists of letters, which implies the equal-length
condition. The separate
\href{https://github.com/AxelHu/entropy-and-tensors/blob/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/diagonal-dimension/Audit.lean}{\texttt{Audit.lean}}
checks axiom dependencies. Neither file is imported by the library.

The Lean statements cover Theorem~\ref{main} and Corollary~\ref{free}.
The two examples are calculations in the text. The more general
invariant-subspace and nondiagonal results of \cite{DO,AO} lie
outside the scope of this formalization.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{1pt}\raggedright
\bibitem{RA} AxelHu, with Dot,
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/real-overlap}{Exact overlap formulas for ergodic projections and $L^q$ dimensions},
preprint, 2026.
\bibitem{DO} AxelHu, with Dot,
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/diagonal-overlap}{Exact overlaps for nonhomogeneous diagonal measures and products of similarities},
preprint, 2026.
\bibitem{DD} AxelHu, with Dot,
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/diagonal-dimension}{A finite-scale proof of the diagonal dimension formula},
preprint, 2026.
\bibitem{AO} AxelHu, with Dot,
\href{https://github.com/AxelHu/entropy-and-tensors/tree/718c7450b1c71325da75f55ed386fa8d35541c4d/papers/affine-overlap}{Exact overlaps for affine measures with zero linear entropy},
preprint, 2026.
\bibitem{Feng} Z. Feng,
Dimension of diagonal self-affine measures with exponentially
separated projections, \arX{2501.17378}.
\bibitem{KK} S. Kittle and C. Kogler,
The exact overlaps conjecture for self-similar measures on the real
line, \arX{2610.10511}.
\bibitem{O} OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/The-entropy-rate-dimension-formula-for-self-similar-measures-on-the-line-September-24-2026}{The entropy-rate dimension formula for self-similar measures on the line},
2026.
\bibitem{R0} A. Rapaport,
Dimension of diagonal self-affine sets and measures via
non-conformal partitions, \arX{2309.03985}.
\bibitem{R} A. Rapaport,
The exact overlaps conjecture for diagonal self-affine sets,
\arX{2612.02048}.
\end{thebibliography}
\end{document}